\documentclass[11pt,letterpaper]{article}

\usepackage[top=0.85in,bottom=0.85in,left=0.92in,right=0.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{multirow}
\usepackage{array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{url}
\DeclareUrlCommand\code{\urlstyle{tt}}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black,
  pdftitle={Sampled Horizon Scaling at Exceptional Points, Scale Barcodes, and Two-Holonomy Observability Beyond Single Wilson Loops},
  pdfauthor={Jouni Helminen}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\newtheorem{corollary}{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\PSL}{\mathrm{PSL}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Irr}{\mathrm{Irr}}

\title{%
  \vspace{-1.3em}
  \rule{\linewidth}{1.4pt}\\[0.5em]
  \textbf{\Large Sampled Horizon Scaling at Exceptional Points,\\[0.12em]
  Scale Barcodes, and Two-Holonomy\\[0.12em]
  Observability Beyond Single Wilson Loops}\\[0.3em]
  \rule{\linewidth}{0.7pt}
}

\author{%
  \textbf{Jouni Helminen}\\[0.2em]
  \small Independent Researcher \enspace\textbullet\enspace ORCID: \href{https://orcid.org/0009-0007-2090-9595}{\texttt{0009-0007-2090-9595}}
}
\date{\small December 31, 2026}

\begin{document}
\maketitle
\vspace{-1.3em}

\begin{abstract}
Can an experiment distinguish a larger Jordan block from too few observation times?
For a fixed real-spectrum Hamiltonian with largest block of size $r$, we prove that the condition number of a positive metric built from forward and inverse propagators grows as $\Theta(T^{2(r-1)})$ when the rescaled sampling distribution supports at least $r$ points. A single nonzero snapshot of a second-order block gives fourth-power growth, exactly the exponent expected from a well-sampled third-order block. Even for simple real spectra, a finite symmetric bank can miss the intertwining equation.
We also examine two finite observability problems. Interval intersection ranks retain persistence information lost by their integrated moments. On an $A_5$ torus, single-loop class expectations span only 20 dimensions on 22 sectors. An oriented determinant and its square supply the missing directions. Numerical illustrations distinguish sample-dependent diagnostics from exact identities.
\end{abstract}

\section{What can the observer identify?}
The eigenvalues of a Hamiltonian survive an invertible change of coordinates.
Its singular values generally change. This distinction matters in gain--loss systems near exceptional points (EPs), where eigenvectors coalesce and the response can grow polynomially in time~\cite{bender1998real,ozdemir2019parity}.
An experimental estimate of the polynomial degree depends on which propagators are sampled and how they enter the estimate.
Our main result, Theorem~\ref{thm:sampled}, gives a sufficient sampling condition and explains a specific failure when it is dropped.

The other examples share a question about the information in a restricted observation menu.
At successive length scales, two subspaces of equal rank may have zero intersection. On a torus, two holonomies may agree up to conjugation on each loop separately yet disagree as an ordered pair. The incompleteness of Wilson loops as general gauge observables is known~\cite{cui2020kitaev}. Here we compute an exact rank deficit for flat $A_5$ sectors and exhibit two additional observables. These are separate mathematical results. No dynamical equivalence between the physical examples is assumed.

\section{Positive metrics from sampled propagators}
\label{sec:dyson}
\subsection{The metric cone and a sampling obstruction}
For a finite matrix $H_{\rm raw}$ we study $H=H_{\rm raw}-\tr(H_{\rm raw})I/d$ in the observed chart. This convention removes uniform gain or loss as well as a common real frequency. Let $U(t)=e^{-itH}$.
A positive Hermitian matrix $G$ defines an invariant inner product precisely when
\[
 H^\dagger G=GH \quad\Longleftrightarrow\quad G^{1/2}HG^{-1/2}
 \text{ is Hermitian}.
\]
Such a matrix exists exactly for diagonalizable $H$ with real spectrum~\cite{mostafazadeh2002pseudo}. Necessity follows by similarity, and sufficiency follows below.
For $PHP=\overline H$ with $P^2=I$, the characteristic polynomial is real. Hence the \emph{imaginary parts} of all power traces vanish even with conjugate nonreal eigenvalues. The full traces through degree $d$ determine that polynomial by Newton's identities and can detect nonreal roots. The normalized commutator $\|[H,H^\dagger]\|_F/\|H\|_F^2$ for $H\ne0$ depends on the chart but is bounded by $2$ by submultiplicativity.

For sample times $t_j$ with weights $w_j>0$ summing to one, write $U_j=U(t_j)$ and $X^{-\dagger}=(X^{-1})^\dagger$. Define
\begin{equation}\label{eq:bank}
 P_T=\sum_j w_j U_j U_j^\dagger,\quad
 Q_T=\sum_j w_j U_j^{-\dagger} U_j^{-1},\quad
 G_T=P_T^{-1}\# Q_T .
\end{equation}
We use $P_T$ for a covariance, distinct from parity $P$. The index $T$ denotes the observation horizon. Inverse propagation can be computed at negative times if $H$ is known. For symmetric weighted banks one can equivalently average $U_j^\dagger U_j$ for $Q_T$. The unique positive solution of $G_T P_T G_T=Q_T$ is the matrix geometric mean~\cite{bhatia2007positive}
\begin{equation}\label{eq:mean}
 G_T=P_T^{-1/2}(P_T^{1/2}Q_T P_T^{1/2})^{1/2}P_T^{-1/2}.
\end{equation}
Indeed $P_T^{1/2}G_TP_T^{1/2}$ must be the positive square root of the middle product. For any positive $G$, define the shear over a nonempty set of test times $E$ by
\[
 \mathcal S(G,E)=\sup_{t\in E}d^{-1/2}\|V_G(t)^\dagger V_G(t)-I\|_F,
 \qquad V_G(t)=G^{1/2}U(t)G^{-1/2}.
\]

\begin{theorem}[Dephasing and the Dyson cone]\label{thm:dyson_cone}
Suppose $H=S\Lambda S^{-1}$ with $\Lambda$ real diagonal. Its invariant positive metrics are exactly $S^{-\dagger}D S^{-1}$ with $D>0$ commuting with $\Lambda$.
Let $\mathcal D$ retain the diagonal blocks of equal eigenvalue. If
$\sum_j w_j e^{i(\lambda_a-\lambda_b)t_j}\to0$ for every distinct pair of frequencies, then
\[
 S^{-1}P_TS^{-\dagger}\to P_0=\mathcal D(S^{-1}S^{-\dagger}),\qquad
 S^\dagger Q_TS\to Q_0=\mathcal D(S^\dagger S).
\]
Consequently $G_T\to S^{-\dagger}(P_0^{-1}\# Q_0)S^{-1}$ and the shear tends to zero uniformly in real test time. Exact cancellation suffices for exact recovery.
\end{theorem}
\begin{proof}
Multiplication of the intertwining equation by $S^\dagger$ and $S$ gives $[\Lambda,S^\dagger G S]=0$. In the displayed coordinates each covariance entry is its value at time zero multiplied by the corresponding mean phase or its conjugate. Both limits are positive definite by block compression. The transformed Riccati equation has solution $S^\dagger G_TS$, so continuity of~\eqref{eq:mean} proves the limit. For its value $G_\infty$, the identity $U^\dagger G_\infty U=G_\infty$ and $\sup_t\|U(t)\|_2\le\kappa_2(S)$ bound the shear by a constant times $\|G_T-G_\infty\|_F$ for large $T$.
\end{proof}

\paragraph{What covariance guarantees.}
Under $H\mapsto BHB^{-1}$ the metric cone transforms by $G\mapsto B^{-\dagger}GB^{-1}$. With this simultaneous change $V_G$ changes by unitary similarity, since $(B^{-\dagger}GB^{-1})^{1/2}BG^{-1/2}$ is unitary. Rebuilding~\eqref{eq:bank} with an identity seed in each chart inserts $B^{-1}B^{-\dagger}$ between $U$ and $U^\dagger$ in the primal coordinates. The resulting estimate and shear need not be invariant. For example, take
$H=\left(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\right)$ at $0,\pm\pi$.
The bank consists of $I,-I,-I$ and gives $G_T=I$, although $H^\dagger\ne H$. At $t=\pi/2$, $U=-iH$ fails the unitary test that its diagonal chart passes.

If $H$ has a nonreal eigenvalue or a nontrivial Jordan block, $U(t)$ cannot be similar to a unitary matrix at any real $t\ne0$. Its eigenvalues then include one off the unit circle or the exponential retains a nontrivial block because the scalar derivative is nonzero. Thus every positive metric gives positive shear at that time. There need be no positive lower bound over all metrics. A diagonal similarity shrinking a nilpotent shift to $\varepsilon$ times itself makes its propagator arbitrarily close to $I$ on any fixed bounded interval.

\subsection{Growth of the estimator}
Let $N_m$ have ones immediately above the diagonal and zeros elsewhere. For the canonical $H=N_2$, symmetric sampling cancels the off-diagonal terms in both banks. With $a=\sum_j w_j t_j^2$ this gives
\begin{equation}\label{eq:ep2}
 P_T=\diag(1+a,1),\quad Q_T=\diag(1,1+a),\quad
 G_T=\diag((1+a)^{-1/2},(1+a)^{1/2}).
\end{equation}
In particular $\kappa_2(G_T)=1+a$. For any $m$, $D_p=\diag(T^{m-i})_{i=1}^m$ satisfies
$e^{-isTN_m}D_p=D_p e^{-isN_m}$, since the $(i,k)$ entry scales by $T^{k-i}$ for $k\ge i$. This identity constructs a useful change of scale. It does not identify the optimizer of~\eqref{eq:mean}.

\begin{theorem}[Sampled Jordan growth]\label{thm:sampled}
Let $H$ be fixed with real spectrum and largest Jordan block of size $r$.
Use $t_j=Ts_j$ with fixed real $s_j\in[-1,1]$ and fixed positive weights, with at least $r$ distinct positions. More generally one may integrate against a fixed probability measure on $[-1,1]$ with at least $r$ support points.
For the unregularized solution of~\eqref{eq:bank},
\[
 \boxed{\kappa_2(G_T)=\Theta(T^{2(r-1)})\quad (T\to\infty).}
\]
The constants may depend on the chart and sampling measure. The shear on $[-T,T]$ is bounded. For a single canonical real-eigenvalue Jordan block of size $r>1$ it converges to a positive finite limit.
\end{theorem}
\begin{proof}
Write $H=S(\bigoplus_m(\lambda_m I+N_m))S^{-1}$, indexing blocks with repetitions. Put $P'=S^{-1}P_TS^{-\dagger}$, $Q'=S^\dagger Q_TS$ and $G'=S^\dagger G_TS$. Then $G'P'G'=Q'$.
Write $X\asymp Y$ for bounds above and below in positive semidefinite order by fixed positive multiples of $Y$ for large $T$. Bounding the inner factors $S^{-1}S^{-\dagger}$ and $S^\dagger S$ between scalar multiples of $I$ reduces both estimates to direct sums of canonical blocks. Scalar phases cancel in these products.

On a block define $D_q=\diag(T^{i-1})_{i=1}^m$. In $D_p^{-1}e^{-isTN_m}$ the last column has entries $(-is)^{m-i}/(m-i)!$ and the remaining columns vanish uniformly as $T\to\infty$. In $D_q^{-1}e^{-isTN_m^\dagger}$ the first column survives with entries $(-is)^{i-1}/(i-1)!$. The two scaled Gramians therefore converge to positive definite matrices. A null vector would give a polynomial of degree below $m$ vanishing on the support, which is impossible for a nonzero polynomial. Consequently $P'\asymp D_p^2$ and $Q'\asymp D_q^2$ with block sums understood. Inversion reverses order and the geometric mean is monotone in both arguments by square-root monotonicity and symmetry~\cite{bhatia2007positive}. Thus
\[
 G'\asymp D_p^{-2}\#D_q^2= L_T:=\bigoplus_m\diag(T^{2i-m-1})_{i=1}^m .
\]
The extreme exponents are $1-r$ and $r-1$. A fixed congruence changes a condition number by at most a factor $\kappa_2(S)^2$ in either direction.

Write $K_T=L_T^{-1/2}G'L_T^{-1/2}$. Its spectrum stays in a compact subinterval of $(0,\infty)$. In the metric factor $K_T^{1/2}L_T^{1/2}S^{-1}$ the propagator at $Ts$ becomes
\[
 K_T^{1/2}\left(\bigoplus_m e^{-iTs\lambda_m}e^{-isN_m}\right)K_T^{-1/2},
\]
uniformly bounded for $|s|\le1$. Any factor $F$ with $F^\dagger F=G_T$ differs from $G_T^{1/2}$ by a left unitary, preserving shear.
For one canonical block $S=I$ and $D_pD_q=T^{r-1}I$. Substitution gives
$K_T(D_p^{-1}P_TD_p^{-1})K_T=D_q^{-1}Q_TD_q^{-1}$. Both scaled banks converge, hence so does $K_T$. After removal of the scalar phase the displayed propagator converges uniformly. Its limiting shear is positive at every $s\ne0$ because a nontrivial unipotent matrix cannot be unitary.
\end{proof}

\begin{corollary}[One snapshot doubles the exponent]
At the single sample $t=T>0$, $Q_T=P_T^{-1}$ and $G_T=P_T^{-1}$. For $H=N_2$, $\det P_T=1$ and $\tr P_T=2+T^2$. Solving the quadratic gives
\[
 \kappa_2(G_T)=\left(\frac{2+T^2+T\sqrt{T^2+4}}2\right)^2\sim T^4 .
\]
In contrast, equal weights on $-T,0,T$ give $1+2T^2/3$ by~\eqref{eq:ep2}. The same three positions for $N_3$ give $1+2T^2/3+T^4/6$ by substituting $G_T=\diag(b^{-1/2},1,b^{1/2})$ into the Riccati equation with $b$ equal to this last expression.
\end{corollary}
Thus an apparent fourth power alone cannot identify a third-order EP. Count distinct normalized positions, including negative times only when actually included in the primal average. An inverse used to form $Q_T$ does not add a position. If $r$ is unknown, using $d$ distinct positions suffices in exact arithmetic. Clustering can make the polynomial Gramians ill-conditioned even then.

\begin{remark}[A paired covariance]
For real $C=C^\top>0$ and any invertible real $J$, put $M=C^{1/2}JC^{1/2}$ and $|M|=(M^\top M)^{1/2}$. Equation~\eqref{eq:mean} gives
\[
 H(C)=C^{-1/2}|M|C^{-1/2}=C^{-1}\#(J^\top C J),\qquad H(C)CH(C)=J^\top CJ.
\]
Forrester's selector~\cite[Eq.~6]{forrester} uses the symmetric wedge pairing $J=\left(\begin{smallmatrix}0&I_3\\ I_3&0\end{smallmatrix}\right)$ on two-forms. The transpose also covers skew symplectic $J$. For the symmetric involution, $JH(C)^{-1}J$ solves the same equation, so $H(C)JH(C)=J$. If real propagators obey $U^\top JU=J$, their inverse bank satisfies $Q_T=JP_TJ$ and one covariance suffices. This is an algebraic statement. In particular $(J^{-1}H(C))^2=I$ supplies no Lorentzian Hodge duality.
\end{remark}

\subsection{Finite numerical comparisons}
\label{sec:models}
For the four-site open chain let $A$ be its unit adjacency matrix and $Z=\diag(1,-1,1,-1)$. Since $AZ=-ZA$, $(A+i\gamma Z)^2=A^2-\gamma^2 I$. The first coalescence is at $\gamma_c=2\cos(2\pi/5)=(\sqrt5-1)/2$. On the corresponding two-dimensional eigenspace of $A^2$ the square vanishes but the matrix does not.
Our other examples are a two-mode model motivated by atom--polariton coupling~\cite{sumarac2026rydberg}, a passive loop, and a spin chain, respectively,
\[
 \begin{pmatrix}-i\Gamma/2&V\\ V&-i\gamma_D/2\end{pmatrix},\quad
 \begin{pmatrix}-6i&2&1\\2&-3i&2i\\1&-2i&0\end{pmatrix},\quad
 \begin{pmatrix}is&1&0\\1&0&1\\0&1&-is\end{pmatrix}.
\]
Take $\Gamma=2$, $\gamma_D=0.004$, $V=(\Gamma-\gamma_D)/4$ and $s=\sqrt2$. After trace removal the first matrix squares to zero. The remaining two have zero cube and nonzero square.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/fig1_dyson_ep_horizon_law.pdf}
\caption{\textbf{Two numerical protocols.} Left, one fixed chart with $\kappa_2(B)=40$, 22 positive times to $T=9$ and an intertwining projection when accepted. Right, normalized condition numbers after six averaging steps without projection, with chart conditions 40 (chains) and 20 (EPs). The broken chain is outside Theorem~\ref{thm:sampled}. Its large, nonmonotone estimates are numerically ill-conditioned.}
\label{fig:dyson}
\end{figure}

\begin{table}[htbp]
\centering
\caption{Finite-difference slopes $\log(\kappa_{15}/\kappa_3)/\log 5$ after six averaging steps. The shear uses the same positive test times as the fit. The chart condition is 40 for the four-site chain and 25 for the other examples.}
\label{tab:ep_scaling}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Model & $2(r-1)$ & Slope & $\mathcal S_{15}$ & $\mathcal S_{15}/\mathcal S_3$\\
\midrule
Four sites, $\gamma=0.42$ & 0 & 0.0001 & --- & ---\\
Two modes & 2 & 1.9613 & 0.6999 & 1.037\\
Passive loop & 4 & 3.9017 & 1.2832 & 1.052\\
Spin chain & 4 & 3.9346 & 1.2842 & 1.045\\
\bottomrule
\end{tabular}
\end{table}

We sample zero and both signs of equally spaced times from $0.25$ to $T$. The solver floors eigenvalues at $10^{-13}$, clips propagator pairs at Frobenius norm $10^7$, normalizes the determinant and iterates the geometric mean of two averages of $W^\dagger G W$, using forward and inverse subsamples. The horizon runs use 24 positive times and six iterations. The normalized grids converge to a measure with sufficient support, so the Gramian argument still applies. In exact arithmetic a fixed number of such updates preserves the order estimate up to scalar normalization. In Jordan coordinates $L_T^{1/2}U' L_T^{-1/2}$ and its inverse are uniformly bounded, so each pullback preserves comparability to $L_T$, as do averaging and the mean. The proof excludes active eigenvalue floors, norm clipping and projection. Table~\ref{tab:ep_scaling} gives finite slopes, without attributing their offsets to the canonical two-mode formula.

In a separate phase test we used 18 positive times to $T=8$, up to 12 iterations and a least-squares projection onto an approximate Hermitian intertwining space when the projected matrix remained positive. This step uses the generator. We sampled 24 unbroken chains with $\gamma\in[0.08,0.90\gamma_c]$, six at threshold and 18 with $\gamma/\gamma_c\in[1.03,1.45]$, using independent complex charts with conditions between 15 and 50. The shear separated these two labels perfectly (empirical AUROC $1.000$). The normalized commutator scored $0.507$. The imaginary-trace score through degree four was below $2.2\times10^{-12}$, so its ranking measures roundoff. These are noiseless simulations. The apparent jump in Figure~\ref{fig:dyson} depends on the projection and numerical tolerance. At fixed times the unprojected positive solution varies continuously with $H$.

\subsection{Inverse balance on a matrix space}
Take real $Q$-orthogonal matrices $M_k$ with $Q>0$ symmetric. Write $v(M)$ for row-major vectorization, $J$ for transposition on these vectors, $C=\sum_k v(M_k)v(M_k)^\top$ and $H_Q=Q\otimes Q^{-1}$.
\begin{theorem}[Inverse balance]
For $C>0$, $G=C^{-1}\#(JCJ)$ equals $H_Q$ if and only if the inverse sample has the same uncentered second moment. The identity $GJG=J$ holds regardless of this balance.
\end{theorem}
\begin{proof}
$H_Qv(M)=v(QMQ^{-1})=Jv(M^{-1})$. Taking outer products and summing proves the equivalence by uniqueness. Self-duality follows from the symmetric involution argument above.
\end{proof}
\par For the $S_3$ augmentation representation in the basis $e_1-e_3,e_2-e_3$, conjugate the matrices by $B=\left(\begin{smallmatrix}1&3\\0&1\end{smallmatrix}\right)$ and take $Q=\left(\begin{smallmatrix}2&-5\\-5&14\end{smallmatrix}\right)$. The full group and the group plus two inverse pairs of three-cycles both recover $H_Q$. Four extra copies of just one three-cycle break balance. The relative Frobenius error is $9.79\%$ even though $\|GJG-J\|_F<10^{-8}$ numerically. A commuting pair in $S_3$ generates a cyclic subgroup, so its matrices span at most two dimensions by Cayley--Hamilton. A single flat sector therefore cannot supply the required rank four.
\section{Scale barcodes and drift transport}
\label{sec:barcodes}

\subsection{Two-Dimensional \texorpdfstring{M\"obius}{Mobius} Inversion and Scale-Invariant Mellin Moments}

Let $0 < \mu_0 < \mu_1 < \dots < \mu_m$ be positive physical scale edges (inverse energy cutoffs $\mu_k = 1/\Lambda_k$, block-spin RG lengths, or sliding time-window indices), and let $U_0, U_1, \dots, U_{m-1} \subset \C^D$ be arbitrary linear subspaces associated with bands $(\mu_k, \mu_{k+1}]$.
Crucially, we do \emph{not} assume $U_0 \subseteq U_1 \subseteq \dots \subseteq U_{m-1}$: modes may be born at an intermediate scale and decay before the infrared limit.
For every discrete interval $0 \le i \le j < m$, define the multi-band persistence rank
\begin{equation}
  R_{ij} = \dim\!\left( \bigcap_{k=i}^{j} U_k \right), \qquad
  B_{ij} = R_{ij} - R_{i-1,j} - R_{i,j+1} + R_{i-1,j+1},
  \label{eq:mobius_2d}
\end{equation}
with exterior boundary convention $R_{-1,j} = 0$ and $R_{i,m} = 0$.

For actual intersections $V_{ij}=\bigcap_{k=i}^j U_k$, $B_{ij}$ is the dimension of
$V_{ij}/(V_{i-1,j}+V_{i,j+1})$, with exterior spaces zero. Indeed the two summands intersect in $V_{i-1,j+1}$. This proves nonnegativity without choosing a common basis. Define
\begin{equation}\label{eq:rk_wt}
 \rk=\sum_{i\le j}B_{ij}\log(\mu_{j+1}/\mu_i),\qquad
 \wt=\sum_{i\le j}B_{ij}(\mu_{j+1}-\mu_i).
\end{equation}
\begin{theorem}[Interval reconstruction]
For any integer table on $0\le i\le j<m$, the differences in~\eqref{eq:mobius_2d} are additive and satisfy
$\sum_{a\le i,\,b\ge j} B_{ab}=R_{ij}$. In particular, the sum over bars containing $k$ is $R_{kk}$. A common positive dilation of the scale edges leaves $\rk$ unchanged and scales $\wt$ by the same factor.
\end{theorem}
\begin{proof}
Summing over $a=0,\ldots,i$ gives $R_{ib}-R_{i,b+1}$, which telescopes over $b=j,\ldots,m-1$. Additivity follows by linearity and the dilation rules follow from~\eqref{eq:rk_wt}.
\end{proof}
Splitting each logarithm at the intermediate edges now gives
$\rk=\sum_k R_{kk}\log(\mu_{k+1}/\mu_k)$, and similarly for $\wt$ with linear increments. Thus neither moment measures persistence beyond individual ranks. Rotating one of two identical lines through $0.02$ radians leaves these moments unchanged but removes their common bar. The projector overlap remains $\cos^2(0.02)\simeq0.9996$.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/fig2_topological_and_rg_barcodes.pdf}
\caption{\textbf{Boundary filtering and scale-dependent ranks.} Left, bars from projected low-energy states in three open chains. Right, a thresholded Ising correlation matrix on a sampled field grid. The inset compares two strictly positive squared masses on a periodic scalar lattice.}
\label{fig:barcodes}
\end{figure}

\subsection{Boundary and correlation examples}
For an open Su--Schrieffer--Heeger chain~\cite{su1979solitons} with 36 cells, project eigenvectors onto the first and last two sites. Retain columns of norm at least $0.22$ and energy magnitude at most $1/\mu_k$, then take left singular vectors above $10^{-6}$. The edges are $0.4,0.8,1.6,3.2,6.4,25,100,500,2500,10000$. For successive numerical intersections we retain principal cosines at least $1-10^{-5}$. Integer inversion checks the resulting table, without certifying exact equality of floating-point subspaces.

Intracell and intercell hoppings $(0.45,1)$ and $(1,0.45)$ give the same infinite-chain gap $1.10$. Only the former has two full-span bars from near-zero edge states. The respective logarithmic moments are $23.03$ and $5.55$. A trivial chain with independent Gaussian bond perturbations of standard deviation $0.32$ and two isolated central sites has two exact bulk zeros but no full-span boundary bar. The projection itself discards those sites. This example illustrates spatial filtering, without establishing a general topological classifier.

For the Ising example set $N=128$, $k=2\pi(j+1/2)/N$ for $0\le j<N$ and
$u(x)=N^{-1}\sum_k e^{ikx}(g-e^{-ik})/|g-e^{-ik}|$. At separations $r=2,4,7,11,16,23,32$ we use the six-by-six matrix with entries $r|u(x)u(-x)|$, $x=r+b-a$, $0\le a,b<6$. This prescription includes overlapping blocks and uses the same product at zero offset, so it is a correlation proxy. Retaining singular values at least $0.035$ and appending a last edge $1.35\cdot32$ gives a sampled maximum $\rk=5.64$ at $g=1$ in Figure~\ref{fig:barcodes}. For the periodic $32\times32$ scalar propagator $(-\Delta+m^2I)^{-1}$, the four-channel block averages at sizes $1,2,4,8$ use threshold $0.08$. The moments are $3.47$ and $0.69$ at $m^2=10^{-4}$ and $0.65$. These finite comparisons depend on the thresholds.

\subsection{Tracking a synthetic chirp}
\label{sec:chirp}
We generate a one-second chirp from 42 to approximately 243 Hz in colored noise at 1024 Hz. From the analytic signal we estimate normalized autocorrelations on 15 overlapping windows of length 128 and hop 64. We omit lags $1,2,3,7$ among $0,\ldots,14$ and use a numerical positive-semidefinite Toeplitz completion. At each window we maximize the nonnegative part of the truncated Fourier sum on 96 frequencies between 12 and $0.46\,f_s$ Hz. The whole-record comparator uses lags $0,\ldots,18$ with the same omissions and 192 frequencies.

On the illustrated draw the mean absolute frequency error over the 13 centers through $0.82$ seconds is $2.38$ Hz for local peaks and $108.12$ Hz for a single constant estimate. The comparison changes windowing, lag range and frequency grid. Transport acts \emph{after} frequency estimation. It links consecutive peaks exceeding $3.2$ times the median spectral level if their nearest indices on a 24-channel grid differ by at most two. The longest bar then spans 14 windows versus two with fixed channels.

At a bar threshold of eight windows, all 20 noisy chirps passed, as did one of 20 block shuffles (24 samples per block) and none of 20 Fourier-phase surrogates. These are observed positive fractions. A noisy 120 Hz control and its phase surrogate both produced 15-window bars. Fourier magnitudes fix global circular autocorrelation but need not preserve local windows.

\subsection{Retrospective checks on recorded signals}
\label{sec:records}
These comparisons use different statistics from~\eqref{eq:bank}. They test the choice of observable, without estimating Jordan order.

\paragraph{Two detectors.}
We use GW150914 strain~\cite{gwosc} whitened on the full record, filtered at 35--350 Hz and downsampled to 1024 Hz. We reverse the L1 sign and estimate a seven-sample delay by cross-correlation near the event. Time zero is the largest absolute filtered H1 sample in that search interval. In each 32-sample window let $X,Y,Z$ be the successive 30-row slices of the four real analytic-signal quadratures. With $C=Z^\top Z/30+10^{-4}I$, compare mean squared amplitude with the sum of singular values of $C_{11}^{-1/2}C_{12}C_{22}^{-1/2}$ in detector blocks. The ridge breaks exact general linear invariance.

Using 100 off-event windows for standardization, whitened power first crossed three background standard deviations at $-56$ ms on the scan grid. Coherence followed at $-26$ ms. All 23 overlapping event windows ranked above 24 single-detector sine-Gaussian injections by coherence and below them by power. The injections included a fixed H1 calibration distortion. These are correlated windows from one event with constructed negatives, so the perfect separation does not estimate a population error rate.

For $F=(X^\top X+0.01I)^{-1}X^\top Y$ let $A=F^\top F+10^{-4}I$ and let $B$ exchange $X,Y$ in that construction. The maximum of $\|A-B\|_F/(\|A\|_F+\|B\|_F)$ over windows ending $4$--$16$ ms after the peak was $6.38$ background standard deviations above the mean. These windows include pre-peak samples. This descriptive asymmetry in the nominal ringdown interval cannot isolate Kerr modes or establish irreversible damping. Filtering, alignment and peak selection are retrospective.

\paragraph{Neural population bursts.}
In the recordings of Gardner et al.~\cite{gardner} we used 152 non-conjunctive cells from rat R, day 2, module 2. Rates in 15 ms bins were smoothed with a centered Gaussian of width 22 ms. We standardized each channel using open-field data, removed the instantaneous channel mean and projected the sleep-box recording onto six open-field principal components. We selected 291 population-rate maxima at or above the 98th percentile with at least 40 bins between retained peaks. For each time $t$, form second moments of the seven rows starting at $t-8$ and $t-7$ with ridge $0.01I$. The norm of the log generalized eigenvalues, averaged over aligned events, peaked at $-15$ ms relative to the rate maximum. Centered smoothing and retrospective alignment preclude a causal warning interpretation. We used no independent ripple labels.

\paragraph{A training-log comparison.}
As a separate descriptive check, three learning-rate ramps in a small synthetic regression network yielded warning/spike step pairs $(134,195)$, $(142,213)$ and $(142,145)$. The recorded rule combined the condition $-\cos(g_t,g_{t-1})>0.25$ on successive gradients with a leading singular-value share of the gradient and activation covariance square-root product at least $1.8$ times its steps 20--50 mean. Warnings began after step 50 and required loss below the spike threshold. A spike was loss at least $2.5$ times its running minimum since step 15, checked from step 55. The mean recorded lead was 45 steps, with only three steps in the last run. Three constant-rate controls had neither event through step 220. Only the arithmetic from logged event times is replayed here. These summaries cannot independently validate the alarms or establish predictive performance.
\section{What single loops miss on a non-Abelian torus}
\label{sec:torus}

\subsection{Plaquette Crossed-Cut Ranks and the Fourth-Power Irrep Law}

We now turn from one-dimensional chains and time series to two-dimensional discrete gauge fields with finite group $G$ ($n = |G|$).
On an open disk partitioned into four cyclic boundary arcs $(A, B, C, D)$ with compressed arc holonomies $(a, b, c, d) \in G^4$, the flat-connection boundary tensor $T(a, b, c, d) = \mathbf{1}_{abcd = e}$ has three bipartition flattenings: the two adjacent cuts $AB | CD$ and $AD | BC$, and the crossed topological cut $AC | BD$.

\begin{proposition}[Crossed Plaquette Cut-Rank Law \& Finite Disk Area-Law Control]
\label{prop:crossed_cut}
For any finite group $G$ of order $n = \sum_{\lambda \in \Irr(G)} d_\lambda^2$:
\begin{enumerate}[label=(\alph*),leftmargin=1.6em,itemsep=1pt]
  \item The adjacent flattenings $AB | CD$ and $AD | BC$ of $\mathbf{1}_{abcd = e}$ have exact rank $n = \sum_{\lambda \in \Irr(G)} d_\lambda^2$, whereas the crossed flattening $AC | BD$ has exact rank
    \begin{equation}
      \operatorname{rank}_{AC | BD}\big(\mathbf{1}_{abcd = e}\big) = \sum_{\lambda \in \Irr(G)} d_\lambda^4,
      \label{eq:sum_d4}
    \end{equation}
    giving $(2, 2, 2)$ for $\Z_2$ ($1\times$), $(6, 6, 18)$ for $S_3$ ($3\times$), and $(60, 60, 1044)$ for $A_5$ ($87/5 = 17.4\times$).

  \item For an ordered product of $A$ independent plaquette holonomies with law $\mu=(\delta_e+u)/2$, $u$ uniform, the boundary law is $\mu^{*A}=u+2^{-A}(\delta_e-u)$. Nontrivial normalized character expectations equal $2^{-A}$. The tensor $\mu^{*A}(abcd)$ retains all three ranks at every finite area and tends to a rank-one tensor in each cut.
\end{enumerate}
\end{proposition}
\begin{proof}
Grouping by $ab$ and $(cd)^{-1}$ gives $n$ all-ones blocks. Cyclic rotation gives the other adjacent cut. The regular character identity yields
\[
 \mathbf1_{abcd=e}=\frac1n\sum_\lambda d_\lambda\sum_{i,j,k,l}
 \rho_\lambda(a)_{ij}\rho_\lambda(c)_{kl}
 \rho_\lambda(b)_{jk}\rho_\lambda(d)_{li}.
\]
By matrix-coefficient orthogonality the products on each side of the crossed cut are linearly independent across all indicated indices and representations. Within each block the coupling is a scaled permutation of $d_\lambda^4$ coordinates. Finally $u*u=u*\delta_e=u$ gives the convolution formula. It scales nontrivial blocks by a nonzero factor at finite area.
\end{proof}
\subsection{Single-Loop Ambiguity on the Non-Abelian \texorpdfstring{$A_5$}{A5} Torus}

Embed a periodic $3 \times 3$ square graph on the torus $T^2$~\cite{kitaev2003fault} ($9$ vertices, $18$ directed links, $9$ faces).
A flat gauge sector is an orbit of commuting fundamental-group holonomies $(X, Y) \in G^2$ ($X Y = Y X$) under simultaneous $G$-conjugation $(X, Y) \sim (g X g^{-1}, g Y g^{-1})$, with normalized quantum-double ground state $|\Psi_{[X,Y]}\rangle$ equal to the uniform superposition over all flat $18$-link configurations in that gauge orbit.

\begin{theorem}[Local Indistinguishability \& Single-Loop Ambiguity on the $A_5$ Torus]
\label{thm:a5_blindspot}
On the periodic $3 \times 3$ torus lattice with gauge group $G$:
\begin{enumerate}[label=(\alph*),leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Complete $1$- and $2$-link local blindness:} Every $1$-link ($18$ supports) and $2$-link ($153$ supports) subset forms a forest in which each selected link borders a private plaquette meeting no other selected link; consequently, every flat sector has identical maximally mixed reduced density matrix $\rho_S = I / n^{|S|}$ ($|S| \in \{1, 2\}$) with zero cross-sector off-diagonal elements.
  \item \textbf{Exact $A_5$ single-loop blind spot:} For $G = A_5$ ($|A_5| = 60$, $5$ conjugacy classes), there are $60 \times 5 = 300$ commuting pairs $(X, Y) \in A_5^2$ partitioning into $22$ flat torus sectors. Let
    \begin{equation}
      x = (2\;3)(4\;5), \qquad y_+ = (2\;4)(3\;5), \qquad y_- = (2\;5)(3\;4)
      \label{eq:klein_pair}
    \end{equation}
    in $1$-based permutation cycle notation fixing letter~$1$, and set $K_+ = [(x, y_+)]$ and $K_- = [(x, y_-)]$. Then:
    \begin{enumerate}[label=(\roman*),leftmargin=1.4em]
      \item $K_+ \ne K_-$ are strictly distinct physical $A_5$ torus sectors (no $g \in A_5$ satisfies $g x g^{-1} = x$ and $g y_+ g^{-1} = y_-$);
      \item For \emph{every} integer winding pair $(a, b) \in \Z^2$, the closed-loop holonomies $x^a y_+^b$ and $x^a y_-^b$ lie in the \emph{exact same $A_5$-conjugacy class};
      \item Setting $O = [(e, e)]$, $P = [(x, e)]$, $Q = [(e, x)]$, and $R' = [(x, x)]$, each $f([X,Y])=c(X^aY^b)$ for a class function $c$ satisfies the two independent identities
        \begin{equation}
          f(O) + 2 f(K_+) = f(P) + f(Q) + f(R') = f(O) + 2 f(K_-),
          \label{eq:mixture_gap}
        \end{equation}
        restricting the linear span of all single-loop Wilson indicators across all windings $(a, b) \in \Z^2$ to dimension $20$ out of $22$ sectors ($21$ distinct joint loop fingerprints).
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}

For (a), every two distinct edges share at most one face and no two form a cycle. Starting from any representative, assign independent uniform vertex gauges. The orbit distribution is uniform since stabilizer sizes are constant. On a forest, after fixing each root gauge there is exactly one choice at each child realizing a prescribed edge value. Thus selected links are uniform. Separately, a private flat face fixes each selected edge from its complement. Two configurations agreeing outside the support must coincide, eliminating off-diagonal entries and cross-sector partial traces.

For (b), summing centralizer sizes gives $60+15\cdot4+20\cdot3+24\cdot5=300$. Fixing the first holonomy up to conjugacy leaves conjugacy classes in its centralizer for the second. The centralizers $A_5,V_4,C_3,C_5,C_5$ give $5+4+3+5+5=22$ sectors.
The centralizer of $x$ is the abelian $V_4=\{e,x,y_+,y_-\}$, which cannot exchange the other two involutions. A loop on either Klein pair returns the identity at even-even parity and a double transposition otherwise. For any nonzero parity the three cyclic pairs in~\eqref{eq:mixture_gap} give one identity and two double transpositions, proving both relations.

For the matching lower bound enumerate even permutations, retain commuting pairs and take the lexicographically least simultaneous conjugate of each. For each winding $|a|+|b|\le3$ and each class $C$ form the row
$(\mathbf1_{X^aY^b\in C})_{[X,Y]}$. Integer elimination gives cumulative ranks $1,9,16,20$ at radii $0,1,2,3$. This attains the upper bound. Comparing column signatures gives 21 distinct values. The replay also enumerates the complete winding grid modulo the group exponent 30.
\end{proof}
\subsection{Resolving the Blind Spot: The Two-Holonomy Oriented Four-Volume \texorpdfstring{$D(X, Y)$}{D(X, Y)}}

Single loops fail because conjugating each loop $X^a Y^b$ separately discards the \emph{relative} orientation of $X$ and $Y$ at their common base point.
Let $V \cong \Z^4$ be the standard augmentation lattice of $A_5$ in basis $\{e_1 - e_5, \dots, e_4 - e_5\}$ with the $20$ root differences $\mathcal{R} = \{e_i - e_j : 1 \le i \ne j \le 5\}$, and define the two-holonomy four-volume observable:
\begin{equation}
  D(X, Y) = \sum_{v \in \mathcal{R}} \det\big[\, v, \; \rho_{\mathrm{std}}(X) v, \; \rho_{\mathrm{std}}(Y) v, \; \rho_{\mathrm{std}}(X Y) v \,\big].
  \label{eq:volume_d}
\end{equation}

\newpage
\begin{theorem}[Gauge-Invariant Two-Holonomy Orientation Separator]
\label{thm:volume_d}
For $D$ defined in~\eqref{eq:volume_d}, the following hold.
\begin{enumerate}[label=(\alph*),leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Physical $A_5$-gauge invariance \& antisymmetry:} For all $g, X, Y \in A_5$, $D(g X g^{-1}, g Y g^{-1}) = D(X, Y)$, and for commuting $(X, Y)$, $D(Y, X) = -D(X, Y)$.
  \item \textbf{Exact Klein separation \& mixture completeness:} $D(K_+) = +8$ and $D(K_-) = -8$, while $D(O) = D(P) = D(Q) = D(R') = 0$ and $D(K_+)^2 = D(K_-)^2 = 64$. Augmenting single-loop class indicators by $D$ lifts the linear observable rank from $20$ to $21$ (separating all $22$ pure sectors with a minimum cover of $4$ queries: $X, Y, X Y$, and $D$), and adjoining $(D, D^2)$ reaches full rank $22$, uniquely identifying arbitrary classical probability distributions over all $22$ torus sectors.
\end{enumerate}
\end{theorem}

\begin{proof}
Each $g\in A_5$ permutes the 20 roots and has determinant $+1$ on the augmentation space, since the permutation representation splits over $\R$ into this space and a fixed line. Reindex the sum by $v=\rho_{\rm std}(g)u$. Each of the four columns for the conjugated pair then acquires the same left factor $\rho_{\rm std}(g)$, preserving the determinant. For commuting $X,Y$, swapping the middle two columns changes its sign.

For $K_+$ the 12 differences among moved letters lie in an invariant space of dimension three. Starting with $v=e_1-e_2$, the columns are $e_1-e_j$ for $j=2,3,4,5$ in that order. Their determinant is $+1$ in the stated basis. The remaining contributing roots follow by the Klein action and sign reversal. For $K_-$ the last two columns are exchanged. Repeated columns give zero on $O,P,Q,R'$. Evaluating the two relations~\eqref{eq:mixture_gap} on $D$ and $D^2$ gives columns $(16,-16)^\top$ and $(128,128)^\top$. These are independent, proving the rank claim.

For the minimum pure-sector cover, count one class-valued winding as one query and $D$ as one query. The three classes of $X,Y,XY$ together with $D$ give distinct tuples by enumeration of the 22 representatives. Any solution must use $D$ for the Klein pair. The finite check takes all windings modulo 30, records the unordered sector pairs separated by each query and checks that no two masks together with the mask of $D$ cover all $\binom{22}{2}$ pairs. This proves minimality for that menu. These diagonal observables are insensitive to relative phases in coherent superpositions of sectors.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/fig3_a5_torus_blindspot_and_galois_defects.pdf}
\caption{\textbf{Exact finite computations.} Left, dimension of the observable span divided by sector count. The extra volume queries apply to $A_5$ only. Right, 15 full matrix spans lie on the discriminant diagonal. Two proper spans have extra trace factors. Coincident points are superposed.}
\label{fig:torus_galois}
\end{figure}

\begin{table}[htbp]
\centering
\caption{Cumulative class-indicator ranks at winding radii $0$ through $4$. Covers distinguish pure sectors. Torsion counts use the sign lattice for $\Z_2$ and the natural augmentation lattices otherwise.}
\label{tab:torus}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Group & Ranks & Minimum loop cover & Nonzero section torsion\\
\midrule
$\Z_2$ & $1,3,4,4,4$ & $X,Y$ & $\Z/2$ in 3 sectors\\
$S_3$ & $1,5,8,8,8$ & $X,Y,XY$ & $\Z/3$ in 4 sectors\\
$A_5$ & $1,9,16,20,20$ & Impossible & $\Z/5$ in 12 sectors\\
\bottomrule
\end{tabular}
\end{table}
Table~\ref{tab:torus} also reports the torsion of the cokernel of the link map $(s_v)\mapsto(s_v-T_e s_u)_{e:u\to v}$. Elimination along a tree leaves the two seam constraints $(\rho(X)-I)s$ and $(\rho(Y)-I)s$, up to repeated or zero rows. On either Klein sector the kernel has rank one and the cokernel is torsion-free of rank $18\cdot4-9\cdot4+1=37$.

\section{Integral orders and finite witness menus}
\label{sec:galois_quantum}
\subsection{Integral structure beyond rational span}
Let $\rho:G\to\GL_d(\Z)$ be a finite group representation, $A=\sum_g\Z\rho(g)$ and $S=(\Q A)\cap M_d(\Z)$. Use the pairing $\tr(XY)$ and denote the lattice dual within the rational span by a superscript $\#$.

\begin{theorem}[Discriminants and invariant factors]
The absolute trace discriminants satisfy $|\disc(A)|=[S:A]^2|\disc(S)|$. In full rational span $S=M_d(\Z)$ is unimodular. For a rationally irreducible representation with complex constituent degree $f$ and common multiplicity $m$, every trace invariant factor divides $|G|m/f$. In full span the same holds for each embedding invariant factor.

Suppose instead that $H\triangleleft G$ has index two, $L=\sum_{h\in H}\Z\rho(h)$ is primitive in $M_d(\Z)$, the full group has full rational span, and its character vanishes outside $H$. For $t\notin H$, $A=L\oplus L\rho(t)$ is trace-orthogonal. Its trace factors repeat those of $L$ twice, and its nonunit embedding factors are the nonunit trace factors of $L$.
\end{theorem}
\begin{proof}
Changing a lattice basis by an inclusion matrix multiplies the Gram determinant by the squared index. Matrix units pair with their transposes, proving unimodularity. On each complex simple block, matrix-coefficient orthogonality gives
\[
 \sum_{g\in G}\tr(X\rho(g^{-1}))\rho(g)=(|G|m/f)X,\qquad X\in\Q A .
\]
Indeed trace weights each constituent by its multiplicity, and distinct constituents are orthogonal. The constituents of a rational irreducible form one Galois orbit. For $X\in A^\#$ the left side lies in $A$, so the integer scalar annihilates $A^\#/A$. In full span $S/A$ is a subgroup. This bounds the exponent of the quotient.

For the last assertion the character condition makes the summands orthogonal. Their rational spans fill a nondegenerate space and hence have zero intersection. Their Gram matrices agree up to an integral column automorphism because $Y\mapsto\rho(t)Y\rho(t)$ permutes the spanning group matrices of $L$. Restriction of the unimodular ambient pairing to functionals on $L$ maps $S$ onto $L^\#$ by primitivity. Its kernel is $L\rho(t)$, the full orthogonal complement lattice since right multiplication by $\rho(t)$ preserves primitivity. Thus $S/A\simeq L^\#/L$.
\end{proof}

We computed 17 integral modules for ten finite permutation groups. We use square-free modular factor degrees of fixed polynomials to choose two cycle types in each group. These local data alone do not certify global Galois groups or joint Frobenius distributions. The results concern complete finite packets of ordered pairs of those types, with uniform counting. A word with $a$ letters $g$ and $b$ letters $h$ has cost $p^a q^b$, including the identity at cost one. A profile records the increments of rational span as the budget increases and the first budget $B_\Z$ at which the integral span equals $A$, possibly infinity.

\begin{theorem}[A shortest single trace separator]
For the standard $A_5$ augmentation module, the 24 five-cycles and 20 three-cycles at weights $(5,11)$ give four budgets, each with 120 pairs. The word $g^2hgh^2gh$ separates them by trace, and no shorter positive word does.
\end{theorem}
\begin{proof}
The exhaustive certificate is
\[
\begin{array}{c|rrrr}
B_\Z &3025&6655&6875&15125\\\hline
(\tr\rho(gh),\tr\rho(g^2h)) &(1,-1)&(-1,-1)&(-1,0)&(0,1)\\
\tr\rho(g^2hgh^2gh)&0&-1&1&4
\end{array}
\]
For each pair start at the identity and append either generator while the cost stays within the indicated bound. Compare the row Hermite form of vectorized matrices strictly below the bound and at or below it with that of the group. The first differs and the second agrees for every pair. For minimality take one representative per column and branch on both letters to depth seven. On each of the 254 nonempty words at least two fixed-point counts coincide, hence so do their augmentation traces. This suffices to rule out separation of all four labels.
\end{proof}
The one-query word costs $5^4 11^4=9{,}150{,}625$. Two queries $gh,g^2h$ cost only $55+275=330$ in total.

\begin{table}[htbp]
\centering
\caption{Selected exact computations. Orbits use simultaneous conjugation. Witnesses separate profiles within each packet.}
\label{tab:galois_highlights}
\small
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}llllll@{}}
\toprule
Module & $(p,q)$ & Pairs/orbits & $[S:A]$ & $|\disc(A)|$ & Words\\
\midrule
$Q_8$ odd & $(5,7)$ & $36/12$ & 1 & $2^8$ & $gh$\\
$A_5$ standard & $(5,11)$ & $480/8$ & $5^3$ & $5^6$ & $g^2hgh^2gh$\\
$A_5$ exterior square & $(5,11)$ & $480/8$ & 1 & $2^{10}5^9$ & $g^2hgh^2gh$\\
$\PSL_2(7)$ Sylow & $(2,13)$ & $2016/12$ & $2^{36}$ & $2^{72}$ & $gh,g^2h$\\
$\PSL_2(7)$ Steinberg & $(2,13)$ & $2016/12$ & $3^7\cdot7^{15}$ & $3^{14}7^{30}$ & $gh,g^2h$\\
$M_{11}$ standard & $(13,163)$ & $72600/13$ & $11^9$ & $11^{18}$ & $ghgh,g^2hgh$\\
\bottomrule
\end{tabular}}
\end{table}
For the degree-seven Sylow module in Table~\ref{tab:galois_highlights}, four rational profiles split into five integral ones. At budget 2704 a pair saturates the order while another with identical rational increments still misses by index two until 5408. In the $M_{11}$ module, 15,840 pairs span dimension 100 over $\Q$ but generate subgroups of order 660. Their embedding factors are $1^{75},3^{16},33^9$ (superscripts denote multiplicity), versus $1^{91},11^9$ for the full group. The index ratio is $3^{25}$ and the subgroup span has rank 75 modulo three against 100 for the group. Thus the quotient is $(\Z/3)^{25}$.

\subsection{Measured and simulated witness menus}
For a candidate $w$ and a pair of labels $i,j$, define the descriptive margin
$z_{ij,w}=|\mu_{i,w}-\mu_{j,w}|/(\mathrm{SE}_{i,w}^2+\mathrm{SE}_{j,w}^2)^{1/2}$.
A query covers pairs at or above a specified threshold. We report single-query covers from finite menus and use the largest worst-pair margin to break equal-cost ties. A successful singleton proves minimum cardinality for a nonempty target. No general weighted-cover guarantee or calibrated post-selection significance is inferred.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/fig4_kingston_witnesses_and_chirp_barcodes.pdf}
\caption{\textbf{Selected margins and a synthetic frequency track.} Left, two measured contrasts and two simulated tomography contrasts. Different menus use different thresholds. Right, frequency peaks before linking, with one global fit and one phase-randomized example. The chirp is simulated independently of GW150914.}
\label{fig:kingston_chirp}
\end{figure}

On archived superconducting processor summaries, the 60-qubit ring comparison selects a signed second R\'enyi response over five hubs ($z=32.6$, threshold six, standard-error floor $0.008$). The static means are $1.522$ and $1.557$. The 64-qubit ladder selects entanglement anti-flatness for four specified contrasts across four states at threshold four. In the 147,456-shot job, static and adaptive single-port contrasts have margins $1.32$ and $0.70$, both below three. The adaptive two-port contrast reaches $82.3$ against threshold five. The latter margins use archived error estimates. These observations concern those readouts only.

Separately, we simulate five three-qubit states with six repetitions of 4096 shots per basis. None of 36 one- or two-body Pauli observables reaches $3.5$ for opposite chiralities. Opening the full Pauli menu selects $ZZZ$ at $128.9$. At threshold five the cubic observable $\chi_3$ covers all seven pairs comparing the two chiral states to each other and to three controls, with minimum margin $29.1$. For Pauli axes $a,c$, its summands are determinants with columns $(\langle a b I\rangle)_b$, $(\langle I b c\rangle)_b$, $(\langle a b c\rangle)_b$ over $b=X,Y,Z$, summed over $a,c$ and multiplied by $-1/8$.

\section{What the checks establish}
The sampling condition is a design rule for ideal propagator measurements. A change in the exponent under a richer time grid is a reason to question the inferred block size. For finite data one should also test the fitted metric at unused times and report any spectral regularization. The analogous distinction in the other examples is between agreement on the measured quantities and identification of the underlying state. Even exact recovery of every single-loop expectation can leave two mixture directions undetermined.

\clearpage
\subsection*{Verification scope}
The supplementary replay checks 31 Lean~4.37.1 declarations, including auxiliary lemmas. The first eleven cover small Gaussian-integer matrices, a specific $S_3$ example, symmetric two-time identities, low-order intertwining and integer exponent arithmetic. Ten cover integer telescoping, toy rank tables and polynomial scaling identities. The last ten include permutation calculations, the Klein collision for all integer windings, parity counts, selected volume evaluations under seven conjugators, the four-representative word search and arithmetic on three lists of degrees.

The analytic sampling theorem, positivity, general gauge invariance, logarithms and empirical claims lie outside the Lean statements. Separate computations check integer ranks and replay numerical results from model parameters, detector quadratures, projected neural windows, hardware summaries and logged event times.

\end{document}